\documentclass[11pt]{article}
\newcommand{\authorname}{David Owen Horace Cutler}
\newcommand{\archivelink}{\href{https://doi.org/10.5281/zenodo.25544530}{doi:10.5281/zenodo.25544530}}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,fancyvrb,tabularx}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,patterns}
\usepackage[most]{tcolorbox}
\definecolor{ink}{HTML}{17324D}
\definecolor{teal}{HTML}{00736B}
\definecolor{rust}{HTML}{B0451F}
\definecolor{sand}{HTML}{E3B44C}
\usepackage[colorlinks,linkcolor=teal,citecolor=teal,urlcolor=teal]{hyperref}
\hypersetup{pdftitle={Moser's worm constant is at least 0.244450},pdfauthor={\authorname}}
\usepackage[nameinlink,capitalise]{cleveref}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\Mp}{M_{+}}
\newcommand{\Mpm}{M_{\pm}}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\T}{\mathsf T}
\setlist{itemsep=3pt,topsep=5pt}
\fvset{fontsize=\small,xleftmargin=1.2em,samepage=true}
\newtcolorbox{note}[1]{colback=ink!4,colframe=ink!55,boxrule=0.5pt,arc=2pt,left=8pt,right=8pt,top=5pt,bottom=5pt,fonttitle=\bfseries,coltitle=ink,colbacktitle=ink!10,title={#1},before skip=10pt,after skip=10pt}
\title{\bfseries\color{ink} Moser's worm constant is at least 0.244450}
\author{\authorname\\[2pt] \normalsize Department of Mathematics, University of Michigan\\ \normalsize\href{mailto:cutler@umich.edu}{\texttt{cutler@umich.edu}}}
\date{22 December 2026}
\begin{document}
\maketitle
\thispagestyle{plain}

\begin{note}{AI disclosure}
ChatGPT Astra 6.3 was used in computing the results. Claude Opus 5.6 (Anthropic) was used in writing, and its role was as follows.
\begin{itemize}[itemsep=1pt,topsep=3pt,leftmargin=1.4em]
\item \emph{Writing.} Working from the author's draft, Claude reorganized the paper and wrote most of its present wording, including the explanations, the expanded proofs and the README. It also drew the figures.
\item \emph{Checking.} Claude reran the computations and wrote the additional checks reported in \cref{sec:audit}.
\item \emph{Not its role.} Claude did not devise the method, find the bound, or produce the test paths, the certificate trees or the original programs.
\end{itemize}
The author is \authorname. Neither AI system is an author.

\smallskip\noindent\emph{Author's review.} The author has reviewed the convex-geometric aspects of the argument. At present, the author does not understand the computational aspects in sufficient detail to vouch fully for their correctness, and is seeking a formalization.
\end{note}

\begin{abstract}
\noindent How small can a convex region be if it must contain a rotated and translated copy of every plane curve of length one? Write $\Mp$ for the infimum of the possible areas. Reflections are \emph{not} allowed. We give a computer-assisted proof that $\Mp\ge0.244450$. The method places a few test curves in all possible ways, bounds the area of their convex hull from below on small boxes of placements, and excludes every box. All computations used for the bound were rerun from the original data for this version. We also explain a shorter computation that gives $\Mp\ge0.243725$ with one small checker. The programs have not been formally verified.
\end{abstract}

\section{The problem and the results}\label{sec:intro}

A \emph{worm} is a rectifiable plane curve of length one. In 1966 Leo Moser asked for the smallest region that can accommodate every worm~\cite{Moser}. We study the convex version with \emph{direct} motions, meaning rotations and translations but no reflections.

A \emph{direct cover} is a compact convex set $K\subset\mathbb R^2$ that contains a rotated and translated copy of every worm. Set
\[
 \Mp=\inf\{\,\abs K : K\text{ is a direct cover}\,\},
\]
where $\abs K$ denotes area. This infimum is the constant in the title. If reflections are allowed as well, the corresponding infimum is written $\Mpm$, and $\Mpm\le\Mp$. For direct covers a curve and its mirror image are two separate demands, and each may be placed independently of the other.

\begin{theorem}[Main result; computer-assisted]\label{thm:main}
Every direct cover has area greater than $0.244450$. Hence
\[
 \Mp\ \ge\ \frac{244450}{10^6}=0.244450 .
\]
\end{theorem}

\begin{theorem}[A weaker bound with a shorter check; computer-assisted]\label{thm:replayed}
Every direct cover has area greater than $0.243725$. The proof needs only \cref{sec:list,sec:box,sec:rows,sec:trees} and one short checker.
\end{theorem}

\Cref{thm:replayed} follows from \cref{thm:main}, but it is worth stating separately. Its proof uses fewer ideas and much less code, so it is the easier result to check and a good introduction to the method.

Both theorems depend on computer programs being correct. The table shows what supports each part.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth}>{\raggedright\arraybackslash}X@{}}
\toprule
Part & Support\\
\midrule
\Cref{thm:main}, $0.244450$ & Every computation used in the proof was rerun for this paper and passed, using the original programs (\cref{sec:audit}). There is no second implementation of the whole final stage.\\
\Cref{thm:replayed}, $0.243725$ & Rerun with output identical to the recorded output. A second, separately written checker also accepts all 111 certificate trees.\\
Formal proof in Lean & Partial. Two groups of certificates remain to be supplied (\cref{sec:formal}).\\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Earlier bounds.}
A lower bound for $\Mpm$ is also a lower bound for $\Mp$, because a direct cover remains a cover when more motions are allowed. An upper bound transfers only if its cover works without reflections. Several recent items below are preprints or registry entries, and we have not checked them.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Bound & Source & Remarks\\
\midrule
$\Mpm\ge 0.2194$ & Wetzel 1973 \cite{Wetzel} & \\
$\Mpm\ge 0.227498$ & Khandhawit--Sriswasdi 2009 \cite{KS} & three test curves\\
$\Mpm\ge 0.232239$ & Khandhawit--Pagonakis--Sriswasdi 2013 \cite{KPS} & \\
$\Mpm> 0.237436$ & Mazur 2026 \cite{Mazur} & \\
$\Mpm\ge 0.239$ & Keller 2026 \cite{Keller} & four test curves; Lean\\
$\Mpm\ge 0.24$ & Ren--Zheng, 17 Dec.\ 2026 \cite{RZ} & preprint\\
\midrule
$\Mp\le \pi/12\approx 0.2618$ & Panraksa--Wichiramala 2021 \cite{PW} & circular sector\\
$\Mp\le 0.257806$ & Tanaka, 12 Dec.\ 2026 \cite{Tanaka} & symmetric kite; Lean\\
\bottomrule
\end{tabular}
\end{center}

Keller also gives a quadrilateral cover of area $0.24633\ldots$ when reflections are allowed. Tanaka's entry reports a worm that this quadrilateral cannot hold without a reflection, so it does not bound $\Mp$ from above.

\begin{remark}
The bounds here concern direct motions only, and the distinction matters. If reflections are allowed, the 148 test paths behind \cref{thm:replayed} \emph{do} fit in an explicit pentagon of area $0.242785\ldots$, which is less than $0.243725$. The files for \cref{thm:main} include a similar pentagon of area $0.243121\ldots$ for a larger family of test paths.
\end{remark}

\section{The argument in outline}\label{sec:outline}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=3.1,line cap=round,line join=round,every node/.style={font=\small}]
 \begin{scope}[shift={(0,0.12)}]\draw[ink,very thick] (0,0)--(1,0);\node at (.5,-.42){segment};\end{scope}
 \begin{scope}[shift={(1.25,-.05)}]\draw[ink,very thick] (0,0)--(.25,.433)--(.5,0);\draw[ink,densely dotted](0,0)--(.5,0);\node at (.25,-.25){triangle path $T$};\end{scope}
 \begin{scope}[shift={(2.05,.38)}]\draw[ink,very thick] (0,0)--(.0361,-.3431)--(.3461,-.3431)--(.3821,0);\node at (.19,-.68){cup};\end{scope}
 \begin{scope}[shift={(2.8,.38)}]\draw[ink,very thick] (.35,0)--(.1864,-.1256)--(.0083,-.3572)--(.2573,-.4297)--(.3189,-.4384)--(.4989,-.4384);\node at (.25,-.68){broad chain};\end{scope}
 \begin{scope}[shift={(.55,-.95)}]\draw[teal,very thick] (0,0)--(.0464,.1427)--(.7464,.1427)--(.7927,.2853);\node at (.4,-.12){zigzag};\end{scope}
 \begin{scope}[shift={(1.75,-.67)}]\draw[rust,very thick] (0,0)--(.0464,-.1427)--(.7464,-.1427)--(.7927,-.2853);\node at (.4,-.4){its mirror image};\end{scope}
\end{tikzpicture}
\caption{Typical test paths, drawn to a common scale from the certificate data. Each has length at most one. A direct cover must contain both the zigzag and its mirror image, placed independently.}
\label{fig:paths}
\end{figure}

Suppose a direct cover $K$ had area at most $q$. It would contain copies of every path in \cref{fig:paths}, and by convexity the hull of those copies. The aim is to show that this hull always has area greater than $q$. There are four steps.

\begin{enumerate}
\item \textbf{Make the problem finite.} Use finitely many polygonal test paths (\cref{sec:list}).
\item \textbf{Bound the placements.} Fix the triangle path $T$. Because $K$ is small, the segment and all other paths can only lie in a bounded set of positions (\cref{sec:box}).
\item \textbf{Exclude a small box of placements.} When positions and angles vary only slightly, the shoelace formula gives a lower bound for the hull area that is almost linear in the placement variables (\cref{sec:rows}). If a weighted combination of such bounds exceeds $q$, the box is impossible.
\item \textbf{Subdivide.} If a box cannot be excluded, cut it in half, shrink it, or insert another required path, and repeat (\cref{sec:trees}).
\end{enumerate}

The record of these decisions is a finite tree, and a checker needs only to confirm each step. That already gives \cref{thm:replayed}. The stronger bound needs two more tools: better area limits for triangles and quadrilaterals inside $K$ (\cref{sec:caps}), and an exact formula for the cost of enlarging a polygon (\cref{sec:cost,sec:newpath}).

\paragraph{Notation.} All decimals in inequalities are exact rationals.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
$K$, $q$ & hypothetical cover, and the area threshold being tested, so $\abs K\le q$\\
$\abs X$ & area of a planar set $X$ (also the length of a vector)\\
$h_X(n)=\max_{p\in X}n\cdot p$ & support function; $n$ need not be a unit vector\\
$\det(u,v)=u_1v_2-u_2v_1$ & twice the signed area of the triangle $0,u,v$\\
$R_\alpha$, $J$ & rotation through $\alpha$; the quarter turn $J=R_{\pi/2}$\\
$F$ & convex hull of the vertices placed so far; it moves with the placement\\
$P$ & a fixed polygon contained in $F$ for every placement in the current box\\
$w_1$, $w_2$ & the width bounds $0.4384384$ and $459725/2^{20}\approx0.438428$\\
\bottomrule
\end{tabular}
\end{center}

\section{A finite list of test paths}\label{sec:list}

\paragraph{Why finitely many paths suffice.}
A direct cover contains every polygonal path of length $\ell\le 1$. To see this, place the path enlarged by the factor $1/\ell$ and contract it about one of its placed vertices. The result stays in the cover by convexity. So any finite list of such paths gives necessary conditions. Conversely, once the listed paths have been placed in $K$, the hull of their vertices is itself a convex set containing all of them. We may therefore replace $K$ by that hull and assume that $K$ is a polygon. Nothing is assumed about its edge directions, or about which vertices lie on its boundary. The reduction applies to an original cover of any shape.

\paragraph{The basic paths.}
The list contains the unit segment, the two sides of length $1/2$ of an equilateral triangle $T$, and two \emph{broad chains}, which are wide in every direction. Their vertices are the following integers divided by the stated denominators.
\[
\begin{array}{rr|rr}
\multicolumn{2}{c|}{\text{chain 1, denominator }10^{10}}&\multicolumn{2}{c}{\text{chain 2, denominator }2^{20}}\\\hline
0&0&0&0\\
-1636465094&-1256237458&-171594&-131725\\
-3417397813&-3571786209&-358336&-374525\\
-926512696&-4296634293&-97151&-450530\\
-310911645&-4384384302&-32601&-459731\\
1488799635&-4384384302&156110&-459731
\end{array}
\]
Each has length at most one. In every direction their widths exceed $w_1=0.4384384$ and $w_2=459725/2^{20}$, respectively.

Both facts are integer checks. For the length, round each link length up to an integer and add. For the width, close the chain to a polygon. Between two consecutive changes of support point the width is a positive sinusoid in the direction angle, hence concave, so its minimum occurs perpendicular to an edge. For each directed edge $e$ from $a$ to $b$, all values $\det(e,p-a)$ are nonnegative, and the square of the largest exceeds $\abs e^2$ times the square of the claimed width.

\paragraph{The remaining paths.}
The simplest of the others are \emph{cups} and \emph{zigzags}. These are three-link chains, each described by a link length $\ell$ and an angle $\alpha$. The links have lengths $\ell,\,1-2\ell,\,\ell$. Their directions are $(-\alpha,0,\alpha)$ for a cup and $(\alpha,0,\alpha)$ for a zigzag. A cup is symmetric under a reflection. A zigzag is symmetric under a half-turn but is not equivalent to its mirror image. The distance between the endpoints of a zigzag is
\[
 2\sqrt{(\tfrac12-\ell)^2+\ell^2+2\ell(\tfrac12-\ell)\cos\alpha},
\]
and it is at least $0.77$ for every zigzag used.

The trees behind \cref{thm:replayed} use 75 paths of this and similar kinds, which we call \emph{models}. Of these, 29 are three-link chains given by $(\ell,\alpha)$, and 46 are chains given by explicit vertices in units of $2^{-46}$. Of the 75 models, 69 are listed with their mirror images. Adding the segment, the triangle path, and broad chain~1 with its mirror image gives 148 labeled paths. Cups are centered at their centroid and the other models at the midpoint of their endpoints, so the chosen center always lies in the hull of the path. Every vertex is within $1/2$ of it.

\Cref{thm:main} uses these paths and three further collections:
\begin{center}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Source file in \file{Direct\_lower\_checks.zip} & Entries & Coordinate denominator\\
\midrule
\file{triangles/paths} & 32 & $10^{10}$\\
\file{quad/Chains.h} & 600 & $2^{20}$\\
\file{joint/list.h}, \file{joint/patterns.h} (the 75 models above) & 75 & mixed\\
\file{joint/xp.h}, \file{joint/paths/p5} & $128+80$ & $2^{20}$\\
\bottomrule
\end{tabular}
\end{center}
The first two files are in the subdirectory \file{dist/direct/prior/prior/}. In the last row, a prefix common to the two lists is counted once.

\section{Only a bounded set of placements matters}\label{sec:box}

Place the triangle path so that its vertices are
\[
 (-\tfrac14,0),\qquad (\tfrac14,0),\qquad (0,\tfrac{\sqrt3}4).
\]
Let the unit segment make angle $\theta$ with the horizontal, and let $x$ be the horizontal coordinate of its midpoint (\cref{fig:pose}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=5,line cap=round,line join=round,every node/.style={font=\small}]
 \draw[gray!60,-{Stealth}] (-.75,0)--(.9,0);\draw[gray!60,-{Stealth}] (0,-.08)--(0,.56);
 \draw[ink,very thick] (-.25,0)--(0,.433)--(.25,0);\draw[ink,densely dotted,thick] (-.25,0)--(.25,0);
 \node[ink,left] at (-.14,.27){$T$};
 \draw[rust,very thick] (-.375,.092)--(.595,.334);\fill[rust] (.11,.213) circle(.012);
 \draw[rust,dashed] (.11,.213)--(.11,0);\node[rust,below] at (.11,0){$x$};
 \draw[gray] (-.375,.092)--(-.02,.092);\draw[rust] (-.125,.092) arc(0:14:.25);\node[rust] at (-.325,.17){$\theta$};
 \node[rust,right] at (.6,.334){unit segment};
\end{tikzpicture}
\caption{The first two bodies. The triangle path is fixed, and the segment has pose $(\theta,x,y)$.}
\label{fig:pose}
\end{figure}

\begin{lemma}[Placement bounds]\label{lem:box}
Let $K$ be a compact convex set containing $T$, a unit segment, and a copy of broad chain~1. Suppose that $\abs{\det(v,z)}\le\delta$ whenever $v,z$ are vectors joining two points of $K$, where $\delta\le 0.4876$. After applying a symmetry to the whole configuration, the following hold.
\begin{enumerate}[label=(\alph*)]
\item The diameter of $K$ is less than $1.114$.
\item $0\le\theta<\frac{20}{64}$. If $\delta\le0.478738$, then $\theta<\frac{15}{64}$.
\item $\abs x<\frac{27}{64}$, and $K$ lies in $[-\frac78,\frac78]\times[\frac7{32}-\frac58,\ \frac7{32}+\frac58]$.
\item A path in $K$ with half-turn symmetry and endpoint distance at least $0.77$ has a direction angle in $[-\frac{11}{16},1]$.
\item If $2\abs v\le w_1$, there is a point $p$ with $p\pm v\in K$. If also $v_y>0.20999$ and $\theta<\frac1{25}$, then $p_y\in[\frac7{32}-\frac18,\frac7{32}+\frac18]$.
\end{enumerate}
\end{lemma}

\begin{proof}
The hypothesis says that if $K$ contains a chord of length $d$, then its width perpendicular to that chord is at most $\delta/d$.

(a) The width of $K$ exceeds $w_1$ in every direction, so $d<\delta/w_1<1.114$ for every chord.

(b) The symmetries of $T$, reversal of the segment, and reflection of the whole configuration put $\theta$ in $[0,\pi/6]$. In our application this reflection is harmless, because the mirror image of a direct cover is again a direct cover. The projection of $T$ perpendicular to the segment has length $g(\theta)=\frac14(\sqrt3\cos\theta+\sin\theta)$, so $g(\theta)\le\delta$. On $[0,\pi/6]$ the function $g$ is increasing. Moreover $g(\frac{20}{64})>0.4889$ and $g(\frac{15}{64})>0.4792$.

(c) The segment has an endpoint at horizontal distance $\abs x+\frac12\cos\theta+\frac14$ from the opposite base vertex of $T$. By (a) this is less than $1.114$, and $\cos\frac{20}{64}>0.9515$ gives the bound on $x$. A point of $K$ with horizontal coordinate $c$ is at distance at least $\abs c+\frac14$ from one of the base vertices, so $\abs c<1.114-\frac14<\frac78$. The width perpendicular to the segment is at most $\delta$, so the vertical extent of $K$ is at most $\delta\cos\theta+1.114\sin\theta<0.8302$. As $K$ contains points at heights $0$ and $\sqrt3/4$, the vertical range follows.

(d) Let $\varphi$ be the angle between the endpoint chord of the path and the segment, modulo $\pi$. Then $0.77\abs{\sin\varphi}\le\delta$. Since $0.77\sin\frac{11}{16}>0.4886$, we have $\abs\varphi<\frac{11}{16}$ for a suitable representative. Half-turn symmetry makes angles modulo $\pi$ equivalent, and $\frac{20}{64}+\frac{11}{16}=1$.

(e) The difference set $K-K$ is convex and centrally symmetric, and its support function is the width of $K$, so it contains the disk of radius $w_1$. Hence $2v=a-b$ with $a,b\in K$, and $p=\frac12(a+b)$ works. For $\theta<\frac1{25}$ the vertical extent is less than $0.533$. Applying this to $p\pm v$ and to the base and apex of $T$ gives $0.109<p_y<0.324$.
\end{proof}

The simplest way to obtain such a $\delta$ uses only area.

\begin{lemma}\label{lem:chords}
If every triangle and quadrilateral contained in $K$ has area at most $t$, then $\abs{\det(v,z)}\le 2t$ for all chord vectors $v,z$ of $K$. In particular this holds with $t=\abs K$.
\end{lemma}
\begin{proof}
Consider the hull of the four endpoints. If the endpoints of $z$ lie on opposite sides of the line through the chord $v$, the two triangles on $v$ have disjoint interiors and total area $\frac12\abs{\det(v,z)}$. Otherwise the larger of the two triangles already has at least that area.
\end{proof}

\section{Area bounds for moving paths}\label{sec:rows}

Fix a box of placements and let $F$ be the hull of all vertices placed so far, including those of $T$. We need lower bounds for $\abs F$ that hold throughout the box. They come from shoelace sums, and the listed points need not be the hull vertices or follow their order.

\begin{lemma}[Cyclic lists]\label{lem:cycles}
Let $p_1,\dots,p_m$ be points of a convex polygon $F$, with indices taken cyclically. Then
\[
 \sum_{i=1}^m\det(p_i,p_{i+1})\le 2\abs F
\]
in each of the following cases:
\begin{enumerate}[label=(\alph*)]
\item $m\le5$;
\item in some direction, the projected steps $p_{i+1}-p_i$, read cyclically and ignoring zeros, consist of at most one run of positive steps and one run of negative steps.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $\sigma$ for the sum. We show that $\sigma$ is at most twice the area of the hull of the listed points, by induction on $m$. The cases $m\le3$ are clear. Let $m\in\{4,5\}$.

\emph{Some $p_j$ lies in the hull of the others.} With the other points fixed, $\sigma$ is an affine function of $p_j$, so moving $p_j$ to a suitable one of the other points does not decrease $\sigma$. The hull of the list is unchanged. The list now visits some point twice, and it splits there into two shorter cycles whose sums add to $\sigma$. Their lengths add to $m\le5$, so at most one of them has length three or more. The other contributes zero, and induction applies.

\emph{All points are extreme.} Slide some $p_j$ parallel to the line through its two neighbors on the hull, in a direction in which $\sigma$ does not decrease. The area of the hull does not change while the points remain in convex position. After a finite distance $p_j$ reaches the extension of an adjacent hull edge. At that moment one of the points lies in the hull of the others, and the first case applies.

(b) Take the direction to be horizontal. If all points lie on one vertical line, then $\sigma=0$. Otherwise the closed path consists of one chain running right and one running left, apart from vertical steps. Its signed area is the integral of the signed vertical distance between the two chains. At each abscissa that distance is at most the length of the vertical section of $F$, even where the chains cross.
\end{proof}

The restriction in (a) is needed: for $m=6$ a list may go round a triangle twice.

\paragraph{Linearizing a rotation.}
Suppose an angle varies by $s$ with $\abs s\le\eta$ about the center of its interval. Let $v$ be a vertex vector already rotated to the central angle. Then
\[
 R_sv=\Bigl(1-\frac{\eta^2}4\Bigr)v+\eta\,\xi\,Jv+r,\qquad \xi=\frac{\sin s}{\eta}\in[-1,1],\qquad \abs r\le\frac{\eta^2}4\abs v ,
\]
because $1-\eta^2/2\le\cos s\le1$. For $\eta=0$ keep $v$ fixed. Rescale the translations to $[-1,1]$ too, and collect all variables in one vector $z$ with $\norm z_\infty\le1$. Vertices of the same path share the same three variables. This coupling is what makes the bounds effective.

\paragraph{From a list to a linear inequality.}
Write each vertex as $p_i+A_iz+r_i$, where $\abs{r_i}\le\varepsilon_i$ and $\abs{A_iz}+\varepsilon_i\le m_i$. Expand the sum in \cref{lem:cycles}. All terms containing a remainder $r_i$ are together at least
\[
 -\sum_i\varepsilon_i\bigl(\abs{p_{i+1}-p_{i-1}}+m_{i+1}+m_{i-1}\bigr),
\]
since the two products of $r_i$ with the constant centers combine into one determinant with $p_{i+1}-p_{i-1}$. Among the rest, collect equal quadratic monomials and use $z_a^2\in[0,1]$ and $z_az_b\in[-1,1]$. The result is a \emph{row}
\begin{equation}\label{eq:row}
 C+G\cdot z\le 2\abs F .
\end{equation}
Lists with more than five vertices are used only when condition (b) has been verified throughout the box. If the sign of one projected step is undecided, both possibilities must satisfy it.

\paragraph{Using the rows.}
Let $C_i+G_i\cdot z\le2\abs F$ be several rows, and let $t_i\ge0$ with $\sum t_i=1$. A placement with $\abs F\le q$ requires $\sum t_iC_i+\sum t_iG_i\cdot z\le2q$. This gives two operations.
\begin{itemize}
\item \textbf{Exclude.} If $\sum t_iC_i-\norm{\sum t_iG_i}_1>2q$, no placement in the box is possible.
\item \textbf{Contract.} Otherwise, bound each single term $G_{i,a}z_a$ by giving every other term its minimum. This may shrink the range of $z_a$. To return from $\xi$ to $s/\eta$, enlarge each end by $\eta^2/6$, because $\abs{s-\sin s}\le\abs s^3/6$.
\end{itemize}

\section{Certificate trees, and proof of Theorem~\ref{thm:replayed}}\label{sec:trees}

A certificate tree prescribes what to do with a box of placements. Its root contains the segment, one cup or explicit chain, and one half-turn symmetric chain, which gives nine placement variables. The data files call the second body the cup and the third the zigzag. Each node carries one of five instructions.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.19\textwidth}X@{}}
\toprule
Instruction & Why no placement is lost\\
\midrule
Split a variable & Both closed halves are examined, including the common endpoint.\\
Contract the box & Every removed placement violates a verified inequality \eqref{eq:row} at threshold $q$.\\
Insert a path & A cover must contain the path somewhere, so all its possible positions are added as new variables.\\
Insert a chord & \Cref{lem:box}(e) provides the chord with a prescribed vector. Its midpoint gives new variables.\\
Exclude & A weighted combination of rows exceeds $2q$.\\
\bottomrule
\end{tabularx}
\end{center}

So the following statement is preserved from each node to its children: \emph{if a placement with area at most $q$ exists, it lies in at least one box still under consideration.} The weights and contractions were found by floating-point optimization, but this does not matter. The checker verifies them in integer arithmetic with outward rounding.

\begin{proof}[Proof of \cref{thm:replayed}, given a successful replay]
Suppose $K$ is a direct cover with $\abs K\le q=0.243725$. By \cref{lem:chords} we may take $\delta=2q=0.48745<0.4876$ in \cref{lem:box}. After a symmetry, the segment therefore has $(\theta,x)\in[0,\frac{20}{64}]\times[-\frac{27}{64},\frac{27}{64}]$. The 111 root rectangles listed in \file{grid} tile this region exactly, as $20\times54=1080$ squares of side $1/64$. In each root the remaining variables range over the intervals of \cref{lem:box}, or over all angles for paths without half-turn symmetry. The checker accepts all 111 trees (\cref{sec:audit}). One root has threshold $0.243725$ and the other 110 have threshold $0.243800$, so none of them contains a placement whose hull has area at most $q$. But the paths placed in $K$ would give such a placement. This contradiction proves the theorem.
\end{proof}

Only \cref{sec:list,sec:box,sec:rows} and this section are needed for this proof. The replay is described in \cref{sec:readme}.

\section{Sharper limits for triangles and quadrilaterals}\label{sec:caps}

From here on we develop the tools for \cref{thm:main}. The first improves \cref{lem:chords}: triangles and quadrilaterals inside a small cover have area noticeably smaller than the cover itself.

\begin{proposition}[Covering polygons; computer-assisted]\label{prop:poly}
A triangle that covers the list of \cref{sec:list} has area greater than $c_3=0.257858$. A polygon with at most four sides that covers the list has area greater than $c_4=531629/2097152>0.2535$.
\end{proposition}

\noindent The proof reduces each statement to a finite search, described after \cref{prop:caps}. First we show how the proposition is used.

\paragraph{Mixed area.}
For a polygon $X$ let $S_X$ be the measure on the unit circle that has, at each outward unit edge normal, an atom equal to the length of that edge. As a function of the direction angle, $h_X$ is a sinusoid between normals, and its derivative jumps by the edge length at a normal. Thus $S_X=h_X+h_X''$ in the weak sense. The shoelace formula reads $\int h_X\,dS_X=2\abs X$, and integration by parts shows that
\[
 2V(X,Y)=\int h_X\,dS_Y=\int h_Y\,dS_X
\]
is symmetric. Since $S_Y\ge0$, the \emph{mixed area} $V$ increases with either argument. We also use Minkowski's inequality $V(X,Y)\ge\sqrt{\abs X\abs Y}$, proved here for completeness.

\begin{proof}[Proof of Minkowski's inequality]
Rescale so that both areas equal one. Let $x_i(t)$ be the abscissa that cuts off area $t$ from the $i$th polygon on its left, and let $\ell_i(t)$ be the length of the vertical section there, so $x_i'=1/\ell_i$ for $0<t<1$. The set $\frac12(X+Y)$ has a vertical section of length at least $\frac12(\ell_1+\ell_2)$ at $\frac12(x_1+x_2)$. Integrating over $t\in[\epsilon,1-\epsilon]$ and letting $\epsilon\to0$, we find that its area is at least
\[
 \int_0^1\frac{\ell_1+\ell_2}2\cdot\frac12\Bigl(\frac1{\ell_1}+\frac1{\ell_2}\Bigr)dt\ge1 .
\]
Since support functions add, that area is also $\frac14(1+2V+1)$. Hence $V\ge1$.
\end{proof}

\begin{proposition}[Area caps]\label{prop:caps}
Suppose $K$ covers the list and $\abs K\le q$. Every triangle in $K$ has area at most $q^2/c_3$, and every quadrilateral in $K$ has area at most $q^2/0.2535$.
\end{proposition}
\begin{proof}
Let $Q\subset K$ be the triangle or quadrilateral. Let $H$ be the intersection of the supporting half-planes of $K$ at the edge normals of $Q$. Then $H$ is a bounded polygon with no more sides than $Q$, it contains $K$, and $h_H=h_K$ at the normals of $Q$. Therefore
\[
 \abs K\ge V(K,Q)=V(H,Q)\ge\sqrt{\abs H\,\abs Q}.
\]
Apply \cref{prop:poly} to $H$.
\end{proof}

Rounded up, the caps are as follows.
\begin{center}
\small
\begin{tabular}{@{}rrr@{}}
\toprule
Threshold $q$ & Triangle cap & Quadrilateral cap\\
\midrule
0.246333&0.235324&0.239369\\
0.245000&0.232784&0.236786\\
0.244600&0.232024&0.236013\\
0.244450&0.231740&0.235724\\
\bottomrule
\end{tabular}
\end{center}
By \cref{lem:chords}, all thresholds in the table allow $\delta=2\times0.239369=0.478738$ in \cref{lem:box}. The angle range therefore shrinks to $0\le\theta<\frac{15}{64}$.

\paragraph{Effect on the rows.}
If a row \eqref{eq:row} comes from a list of three or four points whose cap is $t$, its left side is at most $2t$ and not merely $2q$. We record this by adding $2(q-t)$ to $C$ before comparing with $2q$. Such an adjusted row bounds the hull of its own few points. It is \emph{not} a bound for $F$.

\subsection*{The searches behind Proposition~\ref{prop:poly}}

A point outside a convex polygon violates one of its supporting inequalities, so a failure to fit can be detected with finitely many normals.

\paragraph{Intervals of angles.}
Let $0<b-a<\pi$. On $[a,b]$, a sinusoid $f(t)=A\cos t+B\sin t$ is the combination of $f(a)$ and $f(b)$ with coefficients $\frac{\sin(b-t)}{\sin(b-a)}$ and $\frac{\sin(t-a)}{\sin(b-a)}$. These are nonnegative with sum at least one. If $f$ exceeds a nonnegative threshold at both ends, it exceeds it on the whole interval. Rotations are described by the rational points $(1-t^2,2t)/(1+t^2)$, $0\le t\le1$, and their quarter turns.

\paragraph{Triangles.}
Let $d\ge1$ be the longest side and divide by it, so that the vertices become $(0,0),(1,0),(x,h)$. A reflection of the whole configuration gives $0\le x\le\frac12$. If the area is at most $c_3$, then $dh>w_1$ and $d^2h\le2c_3$, so
\[
 \tfrac13<\frac{w_1^2}{2c_3}<h\le2c_3<\tfrac9{16}.
\]
This uses the segment and broad chain~1 in addition to the 32 triangle tests. The normals $(0,-1),(h,1-x),(-h,x)$ sum to zero, so translations cancel. If a rotated path fits, the sum of its three supports is at most $dh\le\sqrt{2c_3h}$. On a box of shapes, replace the square root of the scaled radicand $r$ by the upper bound $(m^2+r)/(2m)$ with one common $m>0$. For one chosen path vertex per normal, the comparison is then affine in $(x,h)$ at each angle. A strict violation at all corners of the box and at both ends of the angle interval excludes the whole product. The shape grid has denominator $D=2^{24}$ and rotations use $t=k/2^{19}$. Truncating a component costs less than one unit of the path grid. The scaled normals have total $1$-norm $(2+2h)D<5D$, which is why an allowance of $5D$ is subtracted.

\paragraph{Polygons with at most four sides.}
Enlarge a smaller cover about an interior point until its area is exactly $c_4$. Put $b=2c_4$ and let the diameter have endpoints $(0,0),(d,0)$. Triangles on the diameter give $1\le d\le b/w_2<\frac{38}{32}$, and all abscissae lie in $[0,d]$. There are two cases.
\begin{itemize}
\item \emph{The diameter is a diagonal.} The other vertices are $(dp,-rg)$ and $(dq,(1-r)g)$ with $g=b/d$. Reflections place the taller height above the diameter, with abscissa at most $d/2$, so $0\le p\le1$ and $0\le q,r\le\frac12$. Triangles are included by marking a point on the diameter.
\item \emph{The diameter is a side.} Let the taller vertex follow $(d,0)$ counterclockwise. The other vertices are $(dq,g)$ and $(d(pq-r),pg)$ with $0\le p,q\le1$. Convexity gives $r\ge0$, the area gives $g=\frac b{d(1+r)}$, and $g\ge w_2$ gives $r<\frac6{32}$.
\end{itemize}
Interval arithmetic tests the diameter, the strip condition and the projected widths. For three chosen directions $n_1,n_2,n_3$, use the weights $\det(n_2,n_3),\det(n_3,n_1),\det(n_1,n_2)$ when all are nonnegative. The weighted normals then sum to zero, so if a rotated path fits, the weighted sum of its supports is at most the corresponding sum for the quadrilateral.

An upper estimate for the latter sum is maximal at a corner of the four-parameter box. To see this, note that a vertex whose vertical contribution in a given direction is negative is dominated by an endpoint of the diameter, so omit it for that direction. Each remaining projection is convex in each variable separately. Its horizontal term is affine in each variable, and its vertical term is a nonnegative multiple of an affine or reciprocal function in each. Maxima and nonnegative sums preserve this property. Applying convexity in one variable at a time gives the claim, and the omitted vertices may be restored at the corners.

In units of $2^{-20}$, computing $g$ costs less than two units and multiplication by a height ratio less than one more. The nested product in $d(pq-r)$ costs less than $1+\frac{38}{32}$. An allowance of five units per component also covers the truncation of rotations at $t=k/2048$.

\paragraph{The runs.}
The searches are \file{Quadrilaterals.cpp} and \file{Tri.cpp}, the latter with argument \file{257858}. Both are started by \file{dist/direct/prior/prior/angles/verify.sh}. An exclusion must cover all four closed quadrants of rotations. An unresolved shape box is split into closed halves, and reaching the subdivision limit aborts the run. The triangle search visits 905 nodes, and the two quadrilateral searches visit 7\,706\,415 and 861\,723 nodes. No box remains unresolved. The rerun reproduced these numbers.

\section{The cost of enlarging a polygon}\label{sec:cost}

The second new tool uses area that is still unspent. Suppose some paths have been placed with hull $F$, and $\abs F$ is smaller than $q$. The next path must fit into some $K\supseteq F$, and enlarging $F$ in several directions at once costs area. The aim is to say exactly how much.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.92,line join=round,every node/.style={font=\small}]
 \fill[rust!8] (0,.6)--(2.3,3.7)--(4.1,4)--(6.6,.85)--(4.9,.3)--(1.65,.1)--cycle;
 \fill[teal!14] (.5,.85)--(2.6,3.25)--(4.12,3.48)--(5.9,1)--(4.9,.47)--(2,.35)--cycle;
 \fill[ink!18] (1.1,1.05)--(2.85,2.8)--(4.05,2.95)--(5.35,1.12)--(4.75,.68)--(2.25,.6)--cycle;
 \draw[rust,thick] (0,.6)--(2.3,3.7)--(4.1,4)--(6.6,.85)--(4.9,.3)--(1.65,.1)--cycle;
 \draw[teal,thick] (.5,.85)--(2.6,3.25)--(4.12,3.48)--(5.9,1)--(4.9,.47)--(2,.35)--cycle;
 \draw[ink,thick] (1.1,1.05)--(2.85,2.8)--(4.05,2.95)--(5.35,1.12)--(4.75,.68)--(2.25,.6)--cycle;
 \node[ink] at (3.3,1.7){$P$ (fixed)};\node[teal] at (3.3,3.08){$F$};\node[rust] at (3.2,3.64){$K$};
 \draw[rust,dashed] (4.1,4)--(8.6,4);\draw[teal,dashed] (4.12,3.48)--(7.55,3.48);\draw[ink,dashed] (4.05,2.95)--(8.6,2.95);
 \draw[teal,{Stealth}-{Stealth}] (7.25,3.48)--(7.25,4);\node[teal,right] at (7.25,3.74){$a$};
 \draw[ink,{Stealth}-{Stealth}] (8.35,2.95)--(8.35,4);\node[ink,right] at (8.4,3.48){$b$};
 \draw[ink,thick,-{Stealth}] (7.25,1.2)--(7.25,2.3);\node[right] at (7.3,1.75){$n$};
\end{tikzpicture}
\caption{Three nested polygons $P\subseteq F\subseteq K$. In direction $n$, the final body $K$ extends beyond $F$ by $a=h_K-h_F$ and beyond $P$ by $b=h_K-h_P$.}
\label{fig:nested}
\end{figure}

\paragraph{A fixed inner polygon.}
The hull $F$ moves with the placement, so we first find one polygon $P$ contained in $F$ for every placement in the box. Take the hull of representative vertex positions. For each outward edge normal, bound from below the projections of the two moving vertices on that edge, and use the smaller bound as the offset of a half-plane. The intersection of these half-planes lies in every $F$. Indeed, every direction is a nonnegative combination of two consecutive normals, and the moving vertex shared by those two edges reaches both offsets. The program uses the hull of verified grid points in this intersection. If that hull is degenerate, this test is skipped.

\paragraph{The exact cost.}
Where $b>0$, let $\rho=a/b\in[0,1]$. This is the fraction of the gap between $P$ and $K$ that lies outside $F$. The next identity shows that changing $\rho$ quickly with direction is expensive.

\begin{lemma}[Area identity]\label{lem:identity}
Let $P\subseteq F\subseteq K$ be polygons, and let $a=h_K-h_F$ and $b=h_K-h_P$ on the unit circle. Then
\[
 2(\abs K-\abs F)=\int\frac{a^2}b\,dS_P+\int\Bigl(2a-\frac{a^2}b\Bigr)dS_K+\int_{\{b>0\}}\Bigl(a'-\frac ab\,b'\Bigr)^2d\theta ,
\]
where $a^2/b$ is taken to be zero when $a=b=0$. All three terms are nonnegative, and the last integrand equals $b^2(\rho')^2$.
\end{lemma}

\begin{proof}
By symmetry of mixed area the left side is $\int a\,d(S_K+S_F)$. Subtract the first two terms on the right, with $b+\epsilon$ in place of $b$ in the denominators. Since $S_K-S_F=a+a''$ and $S_K-S_P=b+b''$, what remains is
\[
 -\int a(a+a'')+\int\frac{a^2}{b+\epsilon}(b+b'')
 =\int\Bigl(a'-\frac{ab'}{b+\epsilon}\Bigr)^2d\theta-\epsilon\int\frac{a^2}{b+\epsilon}\,d\theta
\]
after integration by parts. For polygons, integrate between consecutive normals and include the jumps of the derivatives. Since $0\le a\le b$, the integrands are uniformly bounded. Almost everywhere on the set $a=b=0$ both derivatives vanish. Let $\epsilon\to0$. Nonnegativity follows from $0\le a\le b$.
\end{proof}

\Cref{app:finite} gives a purely algebraic version, in which the last integral becomes a sum of weighted squares.

\paragraph{Neighboring edges.}
Scale each edge normal $n_i$ of $P$ to have the length of its edge, let $u=h_F-h_P=b-a$, and define
\[
 s_i=b(n_i),\qquad u_i=u(n_i),\qquad \rho_i=1-\frac{u_i}{s_i},\qquad \tau_i=s_i\rho_i^2 ,
\]
with $\rho_i=\tau_i=0$ if $s_i=0$. Here $b$ and $u$ are evaluated at the scaled normals, which multiplies their unit-normal values by the edge length. The first integral in \cref{lem:identity} is $\sum_i\tau_i$. For consecutive edges $i,j$, let $E_{ij}\ge0$ be the contribution of the other two integrals over the open arc between their normals. The next lemma says that a large $\tau_i$ forces a cost at the neighboring edge as well.

\begin{lemma}[Neighboring normals]\label{lem:neighbor}
Let $p$ be the common vertex of edges $i$ and $j$ of $P$. Suppose one point $y\in F$ satisfies $n_i\cdot(y-p)\ge0$ and $n_j\cdot(y-p)\ge L_{ji}\ge0$. Let $D=\abs{\det(n_j,n_i)}$, let $\bar s_i\ge s_i$, and let $\sigma>0$. Then
\[
 E_{ij}+\sigma\tau_j\ \ge\ \frac{L_{ji}\,\tau_i}{D+\bar s_i/\sigma}.
\]
\end{lemma}

\begin{proof}
\emph{Set-up.} Parametrize the arc from $j$ to $i$ by $n(t)=(1-t)n_j+tn_i$ for $0\le t\le1$. Put $r=\abs{n(t)}$, $B(t)=b(n(t))$ and $U(t)=u(n(t))$. Since $h_P(n(t))=p\cdot n(t)$ is affine, $B$ and $U$ are convex and piecewise affine, with $0\le U\le B$. The angular speed is $D/r^2$. At an interior change of support, the slope of $B$ jumps by $D/r$ times the length of the corresponding edge of $K$. Writing $E=E_{ij}$ and using primes for $d/dt$, we obtain
\begin{align*}
 DE&=\int_{(0,1)}\Bigl(B-\frac{U^2}B\Bigr)dB'+\int_0^1\Bigl(U'-\frac{UB'}B\Bigr)^2dt\\
 &=\int_{(0,1)}B\,dB'+\int_0^1U'^2\,dt-\Bigl[\frac{U^2B'}B\Bigr]_{0+}^{1-}.
\end{align*}
The second line is integration by parts with one-sided slopes at the ends. It is valid at zeros of $B$, because $U^2/B$, extended by zero, is Lipschitz: its partial derivatives are at most $2$ and $1$ in absolute value for $0\le U\le B$ and $B>0$.

\emph{Affine $U$.} Use subscripts $0,1$ for values at the endpoints, and let $C$ be the affine function that agrees with $U^2/B$ there. Subtracting $B_0B_1(U_0/B_0-U_1/B_1)^2$ from the second line leaves $\int(B-C)\,dB'\ge0$, since $C\le U\le B$. Hence
\begin{equation}\label{eq:affine}
 DE\ge B_0B_1\Bigl(\frac{U_0}{B_0}-\frac{U_1}{B_1}\Bigr)^2 .
\end{equation}
If $B$ vanishes at an endpoint, use the trivial bound $0$.

\emph{General $U$.} We may assume $L_{ji}\tau_i>0$. Let $G$ be the greatest convex function with $G\le B$ and with the same endpoint values as $U$. It is the lower convex envelope of the endpoint data and the interior corners of $B$, and $G\ge U$. Replacing $U$ by $G$ changes only $\int U'^2$ in the second line, and
\[
 \int_0^1(U'^2-G'^2)\,dt=\int_{(0,1)}(G-U)\,d(U'+G')\ge0 .
\]
So a lower bound for $G$ is a lower bound for $U$.

If $G$ is affine on all of $[0,1]$, then \eqref{eq:affine} gives
\[
 E+\sigma\tau_j\ \ge\ s_j\Bigl[\frac{s_i}D(\rho_i-\rho_j)^2+\sigma\rho_j^2\Bigr]\ \ge\ \frac{s_j\tau_i}{D+s_i/\sigma},
\]
where the last step minimizes over $\rho_j$. Since $s_j\ge L_{ji}$, the claim follows.

Otherwise $G$ touches $B$ for the last time at some $t_*<1$, because $G(1)<B(1)$, and $G$ is affine on $[t_*,1]$. The hypothesis on $y$ gives $B(t)\ge U(t)\ge(1-t)L_{ji}$. Apply \eqref{eq:affine} to $[t_*,1]$, for which the determinant is $(1-t_*)D$, and discard the nonnegative contributions elsewhere. Then
\[
 E\ \ge\ \frac{B(t_*)\,\tau_i}{(1-t_*)D}\ \ge\ \frac{L_{ji}\,\tau_i}D .
\]
This also shows that interior zeros of $B$ need no separate treatment.
\end{proof}

\section{Testing whether another path can fit}\label{sec:newpath}

Now combine the pieces. We ask whether a new path can be added, in any position, without exceeding area $q$.

\paragraph{Step 1: how much area is unspent.}
For rows \eqref{eq:row} and weights $t_i\ge0$ with $\sum t_i=1$,
\begin{equation}\label{eq:residual}
 2(\abs K-\abs F)\ \le\ R:=2q-\sum_it_iC_i+\Bigl\|\sum_it_iG_i\Bigr\|_1 .
\end{equation}
Here the constants $C_i$ must be the \emph{unadjusted} ones, without the correction for short lists in \cref{sec:caps}, because an adjusted row does not bound $F$. The routine \file{residual} removes the correction first.

\paragraph{Step 2: how far each edge can move.}
Let $s_{\max}=2q-2\abs P$. Then $\sum_is_i=2V(K,P)-2\abs P\le s_{\max}$. Projecting the placed vertices gives upper bounds $\bar u_i\ge u_i$. \Cref{lem:identity} gives $(s_i-\bar u_i)_+^2\le Rs_i$, and solving this quadratic inequality shows that $s_i\le\bar s_i$, where
\[
 \bar s_i=\min\Bigl\{s_{\max},\ \bar u_i+\tfrac12\bigl(R+\sqrt{R^2+4R\bar u_i}\bigr)\Bigr\}.
\]

\paragraph{Step 3: a joint limit.}
Choose weights $\omega_i\ge0$ and call edge $i$ \emph{active} if $\omega_i>0$. Each inactive edge gives half of its term $\tau_j$ to each adjacent active edge. Every gap between an active and an inactive edge is used once, and \cref{lem:neighbor} with $\sigma=\frac12$ yields
\[
 \sum_{\omega_i>0}\beta_i\,\frac{(s_i-\bar u_i)_+^2}{s_i}\le R,\qquad
 \beta_i=1+\sum_{\substack{j\text{ adjacent to }i\\ \omega_j=0}}\frac{L_{ji}}{\abs{\det(n_i,n_j)}+2\bar s_i}.
\]
Terms with $s_i=0$ count as zero. Each positive $L_{ji}$ comes from lower projections of a single point, and different gaps may use different points.

If $\lambda\ge0$ and $\omega_i\le f_i\le\lambda\beta_i$ on the active edges, then
\begin{equation}\label{eq:joint}
 \sum_i\omega_is_i\ \le\ \lambda R+2\sum_{\omega_i>0}\bar u_i\Bigl(f_i-\sqrt{f_i(f_i-\omega_i)}\Bigr).
\end{equation}
To prove this, maximize $\omega_is-f_i(s-\bar u_i)_+^2/s$ over $s\ge0$. For $s\le\bar u_i$ the value is at most $\omega_i\bar u_i$, which is no larger than the bound. For $s>\bar u_i$ use $(f_i-\omega_i)s+f_i\bar u_i^2/s\ge2\bar u_i\sqrt{f_i(f_i-\omega_i)}$. Let $A(\omega)$ be the smallest of the bounds \eqref{eq:joint}, $s_{\max}\max_i\omega_i$ and $\sum_i\omega_i\bar s_i$.

\paragraph{Step 4: exclude rotations.}
Let the new path have vertices $z_k$, and suppose it fits after rotation by $\alpha$ and translation by $t$. Then $n_i\cdot(t+R_\alpha z_k)\le h_P(n_i)+s_i$ for all $i,k$. If $\sum_i\omega_in_i=0$, the translation cancels, and for any choice of vertices $k_i$
\[
 \sum_i\omega_i\,n_i\cdot R_\alpha z_{k_i}\ \le\ \sum_i\omega_ih_P(n_i)+A(\omega).
\]
The weights are the determinant triples from the quadrilateral test of \cref{sec:caps}. The right side is nonnegative, because the weighted normals sum to zero. So if the inequality fails at both ends of an arc shorter than $\pi$, it fails on the whole arc. A chain of adjacent arcs can exclude every rotation.

\paragraph{Step 5: exclude translations on the arcs that remain.}
Center the path at the midpoint of its endpoints, so its support function is nonnegative. On an arc, the smaller of two positive endpoint projections of a fixed vertex is another lower bound for the support. For two normals $n_i,n_j$, choose $a,b\ge0$ so that $an_i+bn_j$ has one coordinate equal to zero. Let $d$ be a lower bound for the weighted sum of the two supports of the path. Then
\[
 (an_i+bn_j)\cdot t\ \le\ a\,h_P(n_i)+b\,h_P(n_j)+A(\omega)-d ,
\]
where $\omega$ has entries $a,b$ at $i,j$ and zeros elsewhere. For $d$ one may use the sum of the two separate lower bounds, or the positive endpoint minimum of the combined sinusoid for two fixed vertices. Use the larger of the two, and count it only once. These inequalities enclose $t$. If the left side vanishes and the right side is negative, the arc is excluded. Otherwise the new rotation and translation enter the rows of \cref{sec:rows} like any other placement.

The box is excluded by this path only if every subarc of all four closed quadrants fails.

\section{The exhaustion, and proof of Theorem~\ref{thm:main}}\label{sec:exhaustion}

This section specifies the computation behind \cref{thm:main}. Unless stated otherwise, file names refer to the directory \file{lower/} of \file{Direct\_lower\_checks.zip}. All stages below were rerun for this paper.

Measure $\theta$ and $x$ in units of $1/256$. The 111 roots tile $[0,80]\times[-108,108]$. By \cref{sec:caps} only $0\le\theta<\frac{15}{64}$ is needed, which leaves $[0,60]\times[-108,108]$, or $12\,960$ closed unit cells. The region is then reduced in stages (\cref{fig:map}).

\begin{description}[leftmargin=1.5em,style=nextline]
\item[Stage 1, threshold $0.246333$.]
In stages 1 and 2, paths are relative to \file{dist/direct}. First, the widths, the constants and \cref{prop:poly} are checked, and then the 43 entries of \file{prior/prior/angles/plan}. The driver is \file{verify.sh} in the same directory. Each entry names a root and an interval, on axis 0 for the angle or axis 1 for the displacement, and excludes the part of the root in that interval. The $7\,136$ remaining cells fill
\[
 [0,40]\times[-76,76]\ \cup\ [40,48]\times[-60,72].
\]
\item[Stage 2, threshold $0.245000$.]
Five whole roots are excluded at this threshold. They are marked in \file{prior/main/tiers}, and only their part inside the region left by stage 1 is needed. A further 33 entries in \file{prior/upper/plan} have the same form as in stage 1. Together they leave $3\,744$ cells:
\begin{center}
\small
\begin{tabular}{@{}ccr@{}}
\toprule
$256\,\theta$&$256\,x$&Cells\\
\midrule
$[0,16]$&$[-68,68]$&2\,176\\
$[16,24]$&$[-64,68]$&1\,056\\
$[24,28]$&$[-60,68]$&512\\
\bottomrule
\end{tabular}
\end{center}
\item[Stage 3, base pass at $0.244700$.]
Exactly 48 roots meet these cells in positive area. The program \file{joint/base.cpp} replays their trees at $0.244700$ and defers each box it cannot exclude. Deferred boxes are clipped to $[0,\frac7{64}]$ in angle and $[\frac a{64},\frac{17}{64}]$ in displacement, where $a=-17,-16,-15$ according to whether the left angle index in \file{grid} is below 4, in $[4,6)$, or at least 6. These clips contain all assigned cells. This pass uses only the rows of \cref{sec:rows}, without the caps of \cref{sec:caps}. The threshold $0.244700$ is used only to reject or contract, so its decisions remain valid at the smaller thresholds below.
\item[Stage 3, final passes.]
The deferred boxes are processed in two groups with the tests of \cref{sec:rows,sec:caps,sec:cost,sec:newpath}. Group 3b consists of 20 roots, and group 3a of the other 28. The cells of group 3b, in (angle, displacement), are $[0,8]\times[-20,32]$, $[8,16]\times[-12,36]$, and $[16,24]\times([-36,-12]\cup[12,36])$.
\end{description}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.062cm,y=.062cm,every node/.style={font=\footnotesize}]
 \fill[gray!12] (-108,0) rectangle (108,60);
 \fill[ink!14] (-76,0) rectangle (76,40);\fill[ink!14] (-60,40) rectangle (72,48);
 \fill[teal!38] (-68,0) rectangle (68,16);\fill[teal!38] (-64,16) rectangle (68,24);\fill[teal!38] (-60,24) rectangle (68,28);
 \fill[rust!90] (-20,0) rectangle (32,8);\fill[rust!90] (-12,8) rectangle (36,16);\fill[rust!90] (-36,16) rectangle (-12,24);\fill[rust!90] (12,16) rectangle (36,24);
 \draw[ink] (-108,0) rectangle (108,80);\draw[ink] (-108,60)--(108,60);
 \node at (0,70){excluded by the chord bound (\cref{sec:caps})};
 \node at (0,54){1: excluded at $0.246333$};
 \node at (0,34){2: excluded at $0.245000$};
 \node at (-45,8){3a: $0.244600$};\node[white] at (8,8){\bfseries 3b: $0.244450$};
 \foreach \t in {-108,-76,-36,0,36,76,108} {\draw (\t,0)--(\t,-1.8);\node[below] at (\t,-1.5){$\t$};}
 \foreach \t in {0,28,48,60,80} {\draw (-108,\t)--(-109.8,\t);\node[left] at (-109.5,\t){$\t$};}
 \node[below] at (0,-9){$256\,x$};\node[rotate=90] at (-125,40){$256\,\theta$};
\end{tikzpicture}
\caption{Which computation excludes which segment positions. The threshold in the smallest region, 3b, determines the bound in \cref{thm:main}.}
\label{fig:map}
\end{figure}

\begin{center}
\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Group&Roots&Cells&Tree leaves&Deferred boxes&Blocks&Threshold\\
\midrule
3a&28&2\,560&7\,036\,621&4\,448\,850&557&0.244600\\
3b&20&1\,184&8\,556\,817&5\,513\,992&682&0.244450\\
\midrule
Total&48&3\,744&15\,593\,438&9\,962\,842&1\,239&$\ge0.244450$\\
\bottomrule
\end{tabular}
\end{center}

A \emph{block} is a group of at most 8192 consecutive deferred boxes. The driver \file{joint/verify.sh} regenerates all deferred boxes from the original trees, checks that the blocks account for all of them, and then runs one of four search programs on each block, as listed in \file{joint/jobs}. A block passes only when no box is left. In the original logs, the deferred blocks used 3\,955\,235 splits and 8\,741\,484 contractions. The total of 26\,632\,948 trials includes repeated passes.

The search programs \file{guided}, \file{adaptive}, \file{gate} and \file{lazy} apply the same tests in different orders. They choose directions, weights and splits by floating-point heuristics, and they accept an exclusion only after an integer or interval check. The area caps are computed from the threshold of the block.

\begin{proof}[Proof of \cref{thm:main}, given a successful replay]
Suppose a direct cover has area at most $0.244450$. Its test paths give a placement that satisfies every necessary condition above, so it is never lost and must lie in some final box. In a successful replay every box is excluded at a threshold of at least $0.244450$. This is a contradiction. The replay reported in \cref{sec:audit} was successful, so every direct cover has area greater than $0.244450$. Taking the infimum gives $\Mp\ge0.244450$.
\end{proof}

\section{README: the replay files}\label{sec:readme}

\begin{note}{In short}
The replay files are on Zenodo at \archivelink. The two tree archives alone replay the weaker bound $0.243725$ in about 3 minutes. Together with the checker package they replay the main bound $0.244450$ in about 47 minutes. Both times are for a two-core Linux machine.
\end{note}

\subsection*{The files}

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}l r X@{}}
\toprule
File & Size & Contents\\
\midrule
\file{Multiplier\_trees\_A.zip} & 391 MB & 56 certificate trees in \file{cert/}, a small checker, the model tables, and the expected output for $0.243725$\\
\file{Multiplier\_trees\_B.zip} & 335 MB & the other 55 trees in \file{cert/}\\
\file{Direct\_lower\_checks.zip} & 19 MB & the programs, tables and original logs for $0.244450$, further audits, the Lean files, and an earlier draft of this paper\\
\file{anc.zip} & 16 kB & a tree viewer, a script that replays exactly what \cref{thm:main} needs, and the checks of \cref{sec:audit}\\
\bottomrule
\end{tabularx}
\end{center}
Download all four files from \archivelink. Before use, compare their SHA-256 checksums:
\begin{Verbatim}[fontsize=\footnotesize]
A       e147a234df6b49731fe3966cd7641ab64841a98c952d238eb9fae7fbb0dd6bb8
B       7ca2e5cc0a023d3f9ee53d10c5efed64cd11b2d9bd71de33704e734a49aa7562
checks  84a52102041d6b706011f261e5a7e2c02c48a126f32f7a3034fa41a2285c06f1
anc     5a2b9484718aa92d9ebeb15044c49f7d0076e80fb0f9711edf6dfecada8291f5
\end{Verbatim}
Keep the file names exactly as shown. A browser may add a suffix such as \texttt{(1)}, which the scripts will not recognize.

\subsection*{Looking without running anything}

Unzip archive A. These files are plain text.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}l X@{}}
\toprule
\file{README.md} & the original instructions and the description of the tree format\\
\file{grid} & one line per root: name, cup model, zigzag model, angle range and $x$ range in units of $1/64$, threshold in billionths, and a flag for turning the cup by $90^\circ$ at the start\\
\file{results} & the expected output: for each root, the numbers of leaves, cyclic lists, inserted paths, contractions and chords, then the threshold\\
\file{family.csv} & link lengths and directions of the 75 models, readable in any spreadsheet\\
\file{list.h}, \file{patterns.h} & the models as the checker reads them\\
\file{robust.cpp} & the checker\\
\file{reflection.md} & notes on the pentagon of area $0.242785\ldots$ from \cref{sec:intro}\\
\bottomrule
\end{tabularx}
\end{center}
The bundled \file{README.md} also mentions \file{Multiplier\_worms.pdf} and \file{Multiplier\_geometry.zip}. Neither is needed for the replay. The geometric argument is in \cref{sec:list,sec:box,sec:rows,sec:trees} of this paper.

\subsection*{Setting up}

You need Linux on an x86-64 processor with Bash, Python 3.10 or newer, \file{g++} with C++20 and OpenMP, \file{unzip} and \file{zstd}. No extra Python packages are needed. On Ubuntu or Debian:
\begin{Verbatim}
sudo apt install g++ python3 unzip zstd libzstd-dev libgmp-dev
\end{Verbatim}
To view trees or replay the weaker bound, extract \emph{both} tree archives into the same folder (about 1\,GB):
\begin{Verbatim}
mkdir worms
unzip Multiplier_trees_A.zip -d worms
unzip Multiplier_trees_B.zip -d worms
cd worms
ls cert | wc -l          # should print 111
\end{Verbatim}

\subsection*{Viewing a tree}

The files in \file{cert/} are compressed binary, so a text editor will not show anything useful. Unzip \file{anc.zip}, copy \file{view\_tree.py} from it into the folder \file{worms} and give it a root name and a number of lines. (The first line of the output is wrapped here.)
\begin{Verbatim}
python3 view_tree.py 18_21 12
\end{Verbatim}
\begin{Verbatim}[fontsize=\footnotesize]
root 18_21: cup model 6, zigzag model -1428, angle in [18/64, 20/64],
            x in [21/64, 27/64], area threshold 0.243800
split angle of cup
  split angle of zigzag
    split angle of cup
      split x of cup
        split y of segment
          split angle of cup
            split y of cup
              split x of cup
                split y of segment
                  exclude by weighted lists 1.000 x [7, 8, 1, 2, 4]
                  ...
totals: 7477 split, 7478 leaf, 0 contract, 0 insert, 0 chord, 14112 lists
\end{Verbatim}
Points 1--2 are the ends of the segment, 3--5 are the vertices of $T$, and the cup and zigzag follow, here as 6--9 and 10--13. The line beginning \texttt{exclude} says that in this box the pentagon through points 7, 8, 1, 2, 4 already has area above $0.2438$. A negative model number means the mirror image. The viewer only displays a tree. It does not check it.

\subsection*{Replaying the weaker bound, 0.243725}

\begin{Verbatim}
g++ -O3 -std=c++20 -fsanitize=signed-integer-overflow,shift \
    -fno-sanitize-recover=all robust.cpp -o robust
python3 proof.py 6 > actual      # 6 = number of parallel processes
diff results actual              # no output means success
python3 refcheck.py list.h patterns.h actual
python3 broad.py
python3 parameters.py > repeat.csv
diff family.csv repeat.csv
\end{Verbatim}
The file \file{actual} should end with the lines
\begin{Verbatim}[fontsize=\footnotesize]
Verified 111 rectangles covering 1080 cells at 243725000 billionths
Counter({'polygons': 138584537, 'leaves': 17428635, ...})
Models including mirrors, broad worm, segment and triangle 148
\end{Verbatim}
The checker stops with an error if any tree is rejected. On another platform, the order of equal counters and the last decimals in \file{family.csv} may differ harmlessly. The script \file{broad.py} checks broad chain~1. Together with \file{refcheck.py} it also checks the reflected pentagon.

\subsection*{Replaying the main bound, 0.244450}

Put all four files in one folder. Leave the two tree archives zipped, and extract the other two:
\begin{Verbatim}
unzip Direct_lower_checks.zip
unzip anc.zip
bash Direct_lower_checks/verify.sh short      # seconds: data and logs
bash Direct_lower_checks/verify.sh shapes     # 30 s: triangles, quadrilaterals
bash Direct_lower_checks/verify.sh sample .   # 1 min: 2 of the 48 regions
\end{Verbatim}
Then replay everything that \cref{thm:main} uses. The last number is the number of parallel processes:
\begin{Verbatim}
bash anc/replay_needed.sh Direct_lower_checks \
     Multiplier_trees_A.zip Multiplier_trees_B.zip 4 > replay.log 2>&1
\end{Verbatim}
Success means that \file{replay.log} contains these lines, in this order:
\begin{Verbatim}[fontsize=\footnotesize]
PASS all specified rectangles at .246333
PASS all specified rectangles at .245
PASS 48 regions outside survivors at 244450000 billionths
COMPLETED all
\end{Verbatim}
In the third line, ``outside survivors'' is inherited wording. The list of survivors is empty, so all 48 regions are covered. The log of the run for this paper is \file{anc/replay\_log.txt}. That run was made in two parts, and each part ends with its own \texttt{COMPLETED} line.

The script \file{replay\_needed.sh} calls the programs of the package and leaves out only older runs at $0.244200$ and $0.244400$, which the proof does not use. To run those as well, use
\begin{Verbatim}
bash Direct_lower_checks/verify.sh full . 4
\end{Verbatim}
This takes several times longer. It was not run for this paper.

\medskip\noindent\textbf{If something goes wrong.}
\begin{itemize}
\item \emph{A tree is rejected ``after 0 leaves''.} The checker received no data. Either \file{zstd} is missing or \file{cert/} contains symbolic links, which \file{zstd} silently skips. Use real files.
\item \emph{A tree is missing.} The archives were extracted into different folders.
\item \emph{Python asks you to enable assertions.} Do not use \file{python3 -O}.
\item \emph{A checksum fails.} Extract the package again. Do not write new files into it, and do not edit it.
\item \emph{A long run is interrupted.} Start it again. Only a run that reaches \texttt{COMPLETED} counts.
\end{itemize}

\subsection*{The tree format}

Each decompressed file is a tree in preorder, one instruction after another. Integers are little-endian.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}r X@{}}
\toprule
First byte & Meaning\\
\midrule
0--14 & Bisect this variable. The lower half follows first. Variables come in threes (angle, $x$, $y$) for the segment, the cup, the zigzag, and up to two inserted bodies.\\
252 & Insert a chord. Two signed 32-bit integers, divided by $2^{25}$, give half of its vector.\\
253 & Contract. Cyclic lists follow, then two bytes $a,b$ for each variable, proposing the normalized range $[a/128-1,\ 1-b/128]$.\\
254 & Insert a model. A signed 16-bit model number follows, negative for the mirror image.\\
255 & Exclude. Cyclic lists follow, each with a positive 64-bit weight in units of $2^{-42}$.\\
\bottomrule
\end{tabularx}
\end{center}
A cyclic list is a sequence of distinct point numbers, counted from 1 and ended by a zero. A further zero ends the collection of lists.

\section{What was checked for this paper}\label{sec:audit}

The following checks were carried out by Claude Opus 5.6 while preparing the text. The scripts are in \file{anc.zip}. The package \file{Direct\_lower\_checks.zip} also contains earlier audits by other means, which are not repeated here unless stated.

\paragraph{The main bound, $0.244450$.}
\begin{itemize}
\item \emph{Full rerun.} Every computation listed in \cref{sec:exhaustion} was rerun with \file{replay\_needed.sh} and passed: the checks of widths and constants, both searches behind \cref{prop:poly}, the 43 exclusions at $0.246333$, the 5 roots and 33 exclusions at $0.245000$, and all 1\,239 blocks of the 48 final regions. Stages 1 and 2 took 9 minutes and stage 3 took 38 minutes on two cores. The file checksums inside the package and those of the tree archives were confirmed first. The copy of the package on Zenodo differs from the one used for this run only in three README files and the checksum lists that cover them.
\item \emph{A second program for the polygon searches.} The package contains separate programs, \file{triangle\_exact.py} and \file{quad\_exact.cpp}, for the two statements of \cref{prop:poly}. Both were rerun and passed. So did the package's \file{extended} checks, which include tests that corrupted input is rejected.
\item \emph{Path lengths.} An exact integer check confirmed that the 128, 80 and 600 additional paths in \cref{sec:list} have length at most one.
\item \emph{Counts.} The cell counts 12\,960, 7\,136, 3\,744, 2\,560 and 1\,184 are correct, as are the 48 roots and their division into 28 and 20. The leaf counts of the two groups agree with the tree data.
\item \emph{Source code.} The base pass, and the main control flow and certificate checks of \file{adaptive.cpp}, were read against \cref{sec:rows,sec:caps}. No error was found. This was not a review of every line.
\end{itemize}

\paragraph{The weaker bound, $0.243725$.}
\begin{itemize}
\item \emph{Rerun.} The commands under ``Replaying the weaker bound'' in \cref{sec:readme} succeed, and \file{results} and \file{family.csv} are reproduced exactly.
\item \emph{A second checker.} \file{second.cpp} was written from the formulas in \cref{sec:rows,sec:trees}, with its own model generator. It accepts all 111 trees and reproduces every count: 17\,428\,635 leaves, 138\,584\,537 lists, 11\,459\,100 contractions, 488\,974 inserted paths and 486\,373 chords. It uses extended-precision floating point without rigorous rounding, so it supports \file{robust.cpp} but does not replace it. The smallest margin at a leaf was about $6\times10^{-10}$ in area, far above rounding error. It follows \file{robust.cpp} for the tree format, for the first directions tried in \cref{lem:cycles}(b), and for rounding contracted boxes.
\item \emph{Negative controls.} In a test on one tree, \file{robust.cpp} rejected both a truncated copy and a copy with an extra byte. With the threshold raised to $0.244450$, it rejects all 111 trees. So this checker and these trees alone do not prove \cref{thm:main}.
\end{itemize}

\paragraph{The mathematics.}
\begin{itemize}
\item \emph{Constants.} The lengths and widths of both broad chains, the constants after \cref{prop:poly}, the table of caps, the bounds in \cref{lem:box} and the enclosure of $\pi$ in \cref{app:arith} are correct.
\item \emph{Lemmas.} \Cref{lem:cycles}(a), \cref{lem:identity}, \cref{lem:neighbor}, the inequality behind \eqref{eq:joint} and the identity in \cref{app:finite} passed randomized numerical tests. The algebra in \cref{app:finite} was also confirmed symbolically.
\end{itemize}

\paragraph{What remains open to doubt.}
\begin{itemize}
\item The rerun of \cref{thm:main} used the original programs. An error of reasoning in those programs would not be detected by running them again. A separate audit in the package, in \file{lower/d13}, repeats the arithmetic by other means. It has been run on only two of the 48 final regions, and one of them was rerun for this paper.
\item Neither the programs nor their compilation has a formal correctness proof.
\item The proof has not been refereed.
\end{itemize}

\subsection*{Formal verification}\label{sec:formal}

The package contains a partial formalization in Lean. It was not built for this paper. The theorem \file{Worm.FinitePose.lower} uses a verified triangle computation but still takes two inputs as hypotheses: quadrilateral certificates $d,f$ with \file{QCert.verify d f = true}, and a placement witness \file{ps} with \file{verify97 ps = true}. Of the 129 placement rectangles in the formal partition, 32 are handled under the shape hypotheses and 97 depend on that witness. These rectangles belong to a different subdivision from the 48 roots of \cref{sec:exhaustion}. It remains to convert the existing exclusions into such witnesses, or to verify the original checker in Lean.

\appendix
\section{A finite form of the area identity}\label{app:finite}

For polygons, \cref{lem:identity} can be proved by algebra alone. List the distinct outward unit edge normals of $P$, $F$ and $K$ together in counterclockwise order as $n_i$, with cyclic indices. Put $D_i=\det(n_i,n_{i+1})>0$, and write $p,f,k$ for the lists of values of $h_P,h_F,h_K$ at these normals. For any such list $h$ define
\[
 (Lh)_i=\frac{h_{i-1}}{D_{i-1}}+\frac{h_{i+1}}{D_i}-\frac{\det(n_{i-1},n_{i+1})}{D_{i-1}D_i}\,h_i .
\]
This is the length of the edge with normal $n_i$, or zero if there is no such edge. Indeed, consecutive supporting lines meet at $q_i=(h_{i+1}Jn_i-h_iJn_{i+1})/D_i$, and $q_i-q_{i-1}=(Lh)_iJn_i$. The operator $L$ is symmetric, and $2\abs X=h^\T Lh$ by the shoelace formula.

Let $b=k-p$. Let $\rho_i=(k_i-f_i)/b_i$ if $b_i>0$ and $\rho_i=0$ otherwise. Put $\tau_i=b_i\rho_i^2$ and $\gamma_i=b_i(1-\rho_i)^2$. Then
\[
 \boxed{\;2(\abs K-\abs F)=\tau^\T Lp+(b-\gamma)^\T Lk+\sum_i\frac{b_ib_{i+1}}{D_i}(\rho_i-\rho_{i+1})^2\;}
\]

\begin{proof}
Write the bilinear form $x^\T Ly$ as a sum of terms $d\,(x_iy_j+x_jy_i)$, with $d=1/D_i$ for $j=i+1$ and with $d$ equal to half the diagonal entry for $j=i$. Substitute $p=k-b$ and $f_i=k_i-b_i\rho_i$. In
\[
 k^\T Lk-f^\T Lf-\tau^\T Lp-(b-\gamma)^\T Lk
\]
each term reduces to $d\,b_ib_j(\rho_i-\rho_j)^2$. The diagonal terms vanish whatever the sign of $d$.
\end{proof}

To recover the integral, set $n(t)=(1-t)n_i+tn_{i+1}$. On this gap $a$ and $b$ are affine in $t$. If $b$ is positive at both ends,
\[
 b(t)^2\,\frac d{dt}\frac{a(t)}{b(t)}=b_ib_{i+1}(\rho_{i+1}-\rho_i),\qquad \int_0^1\frac{dt}{b(t)^2}=\frac1{b_ib_{i+1}} .
\]
The angular speed is $D_i/\abs{n(t)}^2$, so the derivative integral over the gap equals the corresponding summand. If $b$ vanishes at an end, then $a/b$ is constant on the open gap wherever it is defined, and both contributions are zero. The identity therefore holds even when some supporting lines coincide.

\section{Arithmetic in the programs}\label{app:arith}

\paragraph{Grids and interval arithmetic.}
Placements use the grid $1/N$ with $N=2^{46}$. The inner polygon and the additional paths of \cref{sec:cost,sec:newpath} use $1/B_0$ with $B_0=2^{20}$. Interval products take the extreme values of all endpoint products and round outwards. For $\abs x\le4$ the expansions of sine and cosine to degree 40 have remainder at most $4^{41}/41!<1/N$. Machin's formula with alternating arctangent series gives
\[
 221069929750888<N\pi<221069929750889 .
\]
Square roots used in certificates are checked by squaring integers.

\paragraph{Rows with fixed representatives.}
Some programs compute rows from single representatives rather than intervals. Let $e$ be the sum of the coordinate interval widths of a vertex center and its angular column. Using lower endpoints increases the allowed remainder by $e$ and the displacement allowance by $2e$. The constant determinant is rounded down. Ten grid units are subtracted for each vertex, to cover three linear and seven possibly nonzero quadratic products, each rounded by less than one unit and multiplied by a monomial of size at most one. The full interval version keeps intervals for the coefficients and accounts for any width it discards.

Floating-point optimization proposes nonnegative weights. They are converted to integers before the combined inequality is verified. A reused row that involves new vertices must be checked again on the current arc. A row that uses only the unchanged parent placement has zero coefficients in the three new variables. After a contracted attempt, the parent system must be restored before the next arc.

\paragraph{The support tests.}
Areas are measured in units of $1/B_0^2$, so converting the residual \eqref{eq:residual} divides by $N/B_0^2=64$ with an outward allowance. For \eqref{eq:joint} let $m=\max\omega_i>0$. Put $y_i=\lceil B_0\omega_i/m\rceil$ and let $z_i\le B_0\beta_i$ be a downward approximation. Choose an integer $\lambda$ with $\lambda z_i\ge B_0y_i$, and take $f_i=\min(2^{30},\lfloor\lambda z_i/B_0\rfloor)\ge y_i$. The subtracted square root is underestimated, and the resulting upper bound is multiplied by $m/B_0$ and rounded up. Cancellation of the translation uses the original weights.

Truncating a rotation costs less than one grid unit per component. A support allowance of $\norm{n_i}_1$ is therefore enough, or $4\norm{n_i}_1$ for a doubled projection centered at the midpoint of the endpoints. For ticks $l<r$ within a quadrant of $U=2048$ ticks, differentiating $2\arctan(t/U)$ shows that every angle in the arc is within $(r-l)U/(U^2+l^2)$ of the angle at the middle index.

\paragraph{Sizes.}
Coordinates are signed 64-bit integers, and products use signed 128-bit integers where needed. A row has at most 25 vertices, and a placement system has at most 31 points and 15 variables. Inner normals have components at most $2B_0$, so their determinants are at most $2^{43}$. The coupled calculation uses slack below $2^{36}$, $z_i\le65B_0$ and $\lambda\le512B_0$. With support excess estimates below $2^{50}$, the scaled objective before the final division is below $2^{126}$. Details are in \file{lowercode/README.md}, \file{lowercode/region.md} and \file{dist/direct/prior/prior/global/Arithmetic.md} in the package. These bounds apply to the released ranges. Sampled runs with sanitizers provide additional tests.

\section*{Acknowledgment of code}
The Lean part of \file{Direct\_lower\_checks.zip} includes adapted portions of the code accompanying Keller's paper~\cite{Keller}, under the Apache License 2.0. The files \file{NOTICE} and \file{LICENSE-Keller} give the details and must be kept when the package is redistributed.


\begin{thebibliography}{99}
\small\setlength{\itemsep}{1pt}
\bibitem{Keller} E. Keller, \emph{Improved bounds for universal convex covers of unit arcs}, \href{https://arxiv.org/abs/2609.21968}{arXiv:2609.21968} (2026).
\bibitem{KPS} T. Khandhawit, D. Pagonakis and S. Sriswasdi, \emph{Lower bound for convex hull area and universal cover problems}, Internat. J. Comput. Geom. Appl. \textbf{23}(3) (2013). \href{https://arxiv.org/abs/1101.5638}{arXiv:1101.5638}.
\bibitem{KS} T. Khandhawit and S. Sriswasdi, \emph{An improved lower bound for Moser's worm problem}, \href{https://arxiv.org/abs/math/0701391}{arXiv:math/0701391} (2009).
\bibitem{Mazur} L. Mazur, \emph{A mixed-area lower bound for Moser's convex worm problem}, 2 September 2026, \href{https://www.proofatlas.ai/formalizations/moser-worm-mixed-area-lower-bound/}{proofatlas.ai}.
\bibitem{Moser} L. Moser, \emph{Poorly formulated unsolved problems of combinatorial geometry}, mimeographed list, 1966.
\bibitem{PW} C. Panraksa and W. Wichiramala, \emph{Wetzel's sector covers unit arcs}, Period. Math. Hungar. \textbf{82} (2021), 213--222.
\bibitem{RZ} F. Ren and S. Zheng, \emph{A zero-float computer-assisted lower bound of 0.24 for Moser's convex worm problem}, preprint, 17 December 2026, \href{https://doi.org/10.5281/zenodo.25318279}{doi:10.5281/zenodo.25318279}.
\bibitem{Tanaka} T. Tanaka, \emph{Moser's worm problem: mirror-symmetric kite SE(2) universal cover (area $\le$ 0.25780534352) and chirality obstruction}, Palomar Registry, 12 December 2026, \href{https://data.palomar-registry.org/entries/PALOMAR-2026-12-12-000007-v1.json}{PALOMAR-2026-12-12-000007}.
\bibitem{Wetzel} J. E. Wetzel, \emph{Sectorial covers for curves of constant length}, Canad. Math. Bull. \textbf{16}(3) (1973).
\end{thebibliography}
\end{document}